\documentclass[11pt]{amsart}
\usepackage{amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Pinned distances on convex analytic ovals},pdfauthor={Peiwei Wu and Qian Peng}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\GG}{\Gamma}
\title{Pinned distances on convex analytic ovals}
\author{Peiwei Wu}
\author{Qian Peng}
\date{December 3, 2026}
\begin{document}
\begin{abstract}
Let \(P\) be a set of \(n\) points on a fixed noncircular, strictly convex,
real-analytic closed plane curve \(\GG\). We prove that some point of \(P\)
determines at least \(n-1-O_\GG(n^{5/6})\) distinct positive distances to
the remaining points; if \(\GG\) lies on an algebraic curve of degree at
most \(d\), the loss improves uniformly to \(O_d(n^{5/7})\). Both bounds
follow from power-saving upper bounds on the number of isosceles triples
\((p,q,r)\in P^3\), obtained by combining o-minimal and algebraic
Elekes--Szab\'o incidence theorems with a global analytic-continuation
argument: the two intersections of the perpendicular bisector of a chord
with \(\GG\) form connected analytic sheets continuing to the same local
graph at the diagonal, so even a local additive incidence relation on
either sheet forces \(\GG\) to have constant curvature and hence to be a
circle. Real analyticity is essential even for a fixed positively curved
oval containing no circular arc: for every \(c\in(\tfrac12,1)\), we
construct a \(C^\infty\) oval of positive curvature with no circular subarc
that supports arbitrarily large finite samples \(P\) in which every pin
sees at most \(c|P|\) distinct distances.
\end{abstract}
\maketitle

\section{The fixed-curve problem}
For a nonempty finite planar point set \(P\) and a pin \(p\in P\), put
\[
  D_P(p)\ =\ \#\{|p-q|:q\in P\setminus\{p\}\}.
\]
Erd\H{o}s~\cite{erdos} asked whether every \(n\)-point set in convex
position contains a point \(p\) with \(D_P(p)\ge\lfloor n/2\rfloor\), a
bound attained at every vertex of a regular \(n\)-gon. For general convex
sets in the plane, Nivasch, Pach, Pinchasi and Zerbib~\cite{nppz} proved
\(\max_{p\in P}D_P(p)\ge(13/36+1/22701)n-O(1)\), and
Kominers~\cite{kominers} has announced a further refinement.

When the point set is constrained to a fixed algebraic curve, an
established line of work due to Charalambides~\cite{charalambides},
Raz, Sharir and de~Zeeuw~\cite{rsz}, and Pach and de~Zeeuw~\cite{pdz}
uses Elekes--Szab\'o incidence bounds to lower-bound the total number of
distinct pairwise distances. In the pinned problem, however, the pin must
belong to \(P\) itself, and what governs \(\max_{p\in P}D_P(p)\) is the
number of distance repetitions at a common pin, namely the count of
isosceles triples.

Throughout this paper, an \emph{oval} means a regular simple closed plane
curve bounding a strictly convex body. A real-analytic oval can have
isolated points of zero curvature. Write \(I(P)\) for the number of
ordered isosceles triples \((p,q,r)\in P^3\) with \(q\ne r\) and
\(|p-q|=|p-r|\).

\begin{theorem}\label{thm:main}
Let \(\GG\) be a noncircular real-analytic oval. For every nonempty
\(n\)-point subset \(P\subset\GG\),
\[
  I(P)\ =\ O_\GG(n^{11/6}),\qquad
  \max_{p\in P}D_P(p)\ \ge\ n-1-O_\GG(n^{5/6}).
\]
If, moreover, \(\GG\) is contained in the zero set of a nonzero real
polynomial of degree at most \(d\), then the bounds improve uniformly to
\(I(P)=O_d(n^{12/7})\) and
\(\max_{p\in P}D_P(p)\ge n-1-O_d(n^{5/7})\).
\end{theorem}

In particular, every fixed noncircular real-analytic oval satisfies
Erd\H{o}s's \(\lfloor n/2\rfloor\) bound for all sufficiently large sample
sizes, and in fact beats it by an asymptotically linear margin, approaching
the full \(n-1\) distances. By contrast, on a circle every pinned distance
has multiplicity at most two so the \(\lfloor n/2\rfloor\) bound holds for
every \(n\), and an elementary conic argument also yields the
\(\lfloor n/2\rfloor\) bound at every sample size on an
ellipse~\cite{conic}. Section~\ref{sec:smooth} shows that the hypotheses of
Theorem~\ref{thm:main} cannot be weakened substantially: real analyticity
cannot be relaxed to \(C^\infty\) smoothness even in the absence of
circular arcs, and the degree dependence in the algebraic bound is
quantitatively unavoidable.

The incidence theorems of Chernikov, Peterzil and Starchenko~\cite{cps} and
Solymosi and Zahl~\cite{sz} yield power savings for a ternary relation on
finite grids unless the relation admits a local additive representation
after separate coordinate reparametrizations. On a circle such a relation
does occur, because the perpendicular bisector of a chord meets the circle
at its two angular midpoints. The geometric core of our proof is that on a
real-analytic oval, even an additive relation holding on a single tiny open
patch of triples (possibly on the far intersection branch of the
perpendicular bisector) propagates globally to the diagonal and forces the
oval to have constant curvature.

\section{The two bisector intersections}
\begin{lemma}\label{lem:sheets}
The distinct ordered pairs \((q,r)\) on a real-analytic oval \(\GG\) form a
connected open annulus. For each pair \((q,r)\), the perpendicular bisector
of the chord \(qr\) meets \(\GG\) transversely in exactly two points, each
varying real-analytically with \((q,r)\) on the annulus. Moreover, both
global analytic sheets continue analytically to the same local analytic
graph at any coincident triple \((p,q,r)=(w,w,w)\).
\end{lemma}
\begin{proof}
Because \(\GG\) bounds a strictly convex body, the chord midpoint
\(m=\tfrac12(q+r)\) lies in its open interior. The line through \(m\)
orthogonal to \(r-q\) therefore intersects the convex body in a
nondegenerate segment and crosses the boundary \(\GG\) transversely at both
endpoints, since every tangent line to \(\GG\) is supporting. The sign of
\(\det(r-q,\,p-m)\) separates the two intersections globally, and the
implicit function theorem shows that each intersection defines a
real-analytic map on the space of ordered distinct pairs \((q,r)\).
Parametrizing \(\GG\) by a circle and writing \(r\) via a positive angular
increment in \((0,2\pi)\) from \(q\) exhibits this space as an open
annulus, which is connected.

Near any point \(w=g(s)\) in a local regular analytic parametrization of
\(\GG\), the bisector condition in parameters \(z,x,y\) for \(p,q,r\) reads
\[
  \Bigl(g(z)-\tfrac12\bigl(g(x)+g(y)\bigr)\Bigr)\cdot
  \frac{g(y)-g(x)}{y-x}\ =\ 0.
\]
The divided difference extends analytically across the diagonal \(x=y\),
and at \(z=x=y=s\) the partial derivative with respect to \(z\) equals
\(|g'(s)|^2>0\). By the implicit function theorem, the equation has a
unique local analytic solution \(z=k(x,y)\) near \((s,s)\); it is symmetric
in \(x\) and \(y\), with \(k(x,x)=x\) and \(k_x=k_y=1/2\) along the
diagonal. On each open half (\(x<y\) and \(x>y\)) of a sufficiently small
rectangle around \((s,s)\), the sign of \(\det(g(y)-g(x),\,g(k(x,y))-m)\)
is constant, and interchanging \(x\) and \(y\) reverses it. Hence each of
the two global sheets contains one open half of the same local graph
\(z=k(x,y)\).
\end{proof}

\begin{lemma}\label{lem:web}
Suppose that some nonempty open patch of one of the two bisector sheets in
Lemma~\ref{lem:sheets} admits a relation
\[
  A(x)+B(y)+C(z)=0
\]
with separate real-analytic local diffeomorphisms \(A,B,C\) (or, more
generally, that the Blaschke numerator \eqref{eq:blaschke} below vanishes
identically on a nonempty open patch of one sheet). Then \(\GG\) is a
circle.
\end{lemma}
\begin{proof}
Choose a positively oriented real-analytic periodic parametrization of
\(\GG\), for instance by polar angle about an interior point, and lift the
annulus of distinct pairs to the connected open strip \(0<y-x<2\pi\). On
this strip, the chosen bisector sheet lifts to a real-analytic function
\(z=P(x,y)\). Wherever \(A(x)+B(y)+C(P(x,y))=0\) holds with nonvanishing
derivatives \(A',B',C'\), differentiating gives \(P_x/P_y=A'(x)/B'(y)\)
and hence \(\partial_x\partial_y\log|P_x/P_y|=0\). Clearing denominators by
multiplying by \(P_x^2P_y^2\) expresses this condition as the vanishing of
the real-analytic Blaschke numerator
\begin{equation}\label{eq:blaschke}
  \mathcal{B}(P)\ :=\
  P_y^2\bigl(P_xP_{xxy}-P_{xx}P_{xy}\bigr)
  -P_x^2\bigl(P_yP_{xyy}-P_{yy}P_{xy}\bigr)\ =\ 0.
\end{equation}
Note that the vanishing of \(\mathcal{B}(P)\) is invariant under separate
analytic (or holomorphic) coordinate changes of \(x\), \(y\), and \(z\)
with nonvanishing derivatives.

If \(\mathcal{B}(P)\) vanishes on a nonempty open subset of the connected
strip \(0<y-x<2\pi\), analytic continuation forces \(\mathcal{B}(P)\equiv0\)
on the entire strip, including points where an individual partial
derivative vanishes. By Lemma~\ref{lem:sheets}, this relation extends
across one side of the diagonal to the local graph \(z=k(x,y)\), on which
\(k_xk_y\ne0\) after shrinking the neighborhood around \((s,s)\). Thus
\(\partial_x\partial_y\log|k_x/k_y|=0\) holds on a small square centered at
\((s,s)\), so integrating gives \(k_x/k_y=a'(x)/b'(y)\) for local
real-analytic functions \(a,b\) with nonvanishing derivatives. Since the
gradients of \(k\) and \(a(x)+b(y)\) are everywhere proportional, the
implicit function theorem yields \(k(x,y)=H(a(x)+b(y))\) with \(H\) locally
invertible. Symmetry \(k(x,y)=k(y,x)\) forces \(a(x)+b(y)=a(y)+b(x)\), so
\(a-b\) is constant, and \(k(x,x)=x\) then gives \(2a(k(x,y))=a(x)+a(y)\).

Setting \(h(u)=g(a^{-1}(u))\), we obtain a local regular analytic
reparametrization of \(\GG\) in which the chords from \(h(u)\) to
\(h(u+v)\) and \(h(u-v)\) have equal lengths for all sufficiently small
\(v\). Equivalently, the Taylor expansion of \(|h(u+v)-h(u)|^2\) in \(v\)
has vanishing odd coefficients. Its cubic coefficient is \(h'\cdot h''\),
forcing \(|h'|\) to be constant. Differentiating \(h'\cdot h''=0\) twice in succession gives \(h'\cdot h'''=-|h''|^2\) and \(h'\cdot h''''=-3h''\cdot h'''\),
so the quintic coefficient simplifies to
\[
  \tfrac1{12}h'\cdot h''''+\tfrac16h''\cdot h'''
  \ =\ -\tfrac1{12}h''\cdot h'''.
\]
Its vanishing forces \(|h''|\) to be constant as well. By the Frenet
equations, a constant-speed plane arc of constant unsigned curvature lies
on a line or a circle (including the zero-curvature case). By analytic
continuation, the entire oval \(\GG\) satisfies the equation of that line
or circle; being regular, simple, and closed, it cannot lie on a line and
must therefore coincide with that circle.
\end{proof}

\section{Bounds on finite grids}\label{sec:grids}

\subsection*{The real-analytic case}
Because \(\GG\) is compact and real-analytic, it is covered by finitely
many regular real-analytic parametrizations defined on compact closed
intervals, so \(\GG\) is definable in the o-minimal structure
\(\RR_{\mathrm{an}}\) of restricted analytic functions (and hence in
\(\RR_{\mathrm{an},\exp}\)). Cover \(\GG\) by finitely many relatively
open interval charts whose chart maps and inverses are definable and
real-analytic. For each triple of charts \((\gamma_\alpha,\gamma_\beta,
\gamma_\gamma)\) on open intervals \(I_\alpha,I_\beta,I_\gamma\), define
the \(\RR_{\mathrm{an}}\)-definable ternary relation
\begin{multline*}
  Q\ =\ \bigl\{(x,y,z)\in I_\alpha\times I_\beta\times I_\gamma :\\
    \gamma_\alpha(x)\ne\gamma_\beta(y),\
    |\gamma_\gamma(z)-\gamma_\alpha(x)|^2
    =|\gamma_\gamma(z)-\gamma_\beta(y)|^2\bigr\}.
\end{multline*}
Every one-coordinate fiber of \(Q\) is finite: fixing \((x,y)\) leaves at
most two values of \(z\) by Lemma~\ref{lem:sheets}, while fixing a pin
\(\gamma_\gamma(z)\) and one endpoint \(\gamma_\alpha(x)\) restricts
\(\gamma_\beta(y)\) to the intersection of \(\GG\) with a circle (or a
single point if the radius is zero), which must be finite because
infinitely many intersections on the compact noncircular oval \(\GG\) would
accumulate and force \(\GG\) to coincide with that circle by the identity
theorem. By o-minimal uniform finiteness, all one-coordinate fibers of
\(Q\) have uniformly bounded cardinality.

Apply Chernikov, Peterzil and Starchenko
\cite[Corollary~6.21 and Remark~6.22]{cps} in \(\RR_{\mathrm{an},\exp}\).
For any fiber-finite definable ternary relation \(Q\) on real intervals,
either \(|Q\cap(X\times Y\times Z)|=O_Q(n^{11/6})\) for all finite sets
\(X,Y,Z\) of size at most \(n\), or there exist nonempty open subintervals
\(U\subset I_\alpha\), \(V\subset I_\beta\), \(W\subset I_\gamma\) and
definable bijections \(A,B,C\) from these intervals onto a common
neighborhood of zero such that the part of \(A(x)+B(y)+C(z)=0\) in their
product lies in \(Q\). By Remark~6.22 of~\cite{cps}, in
\(\RR_{\mathrm{an},\exp}\) the bijections and their inverses may be taken
real-analytic. Near \((A^{-1}(0),B^{-1}(0),C^{-1}(0))\), the equation is
therefore a real-analytic graph over a small connected rectangle.
Since the two global bisector sheets of Lemma~\ref{lem:sheets}
are disjoint closed-and-open components of the bisector locus over
\(\{q\ne r\}\), this connected graph lies entirely in one labeled sheet,
contradicting Lemma~\ref{lem:web}. Hence the \(O_Q(n^{11/6})\) alternative
holds for every chart triple. Summing over the finitely many chart triples
(enlarging coordinate sets with fewer than \(n\) points if necessary)
yields \(I(P)=O_\GG(n^{11/6})\).

\subsection*{The algebraic case}
Suppose now that \(\GG\) lies in the zero set of a nonzero real polynomial
of degree at most \(d\). Factoring this polynomial over \(\CC[x,y]\), the
identity theorem guarantees an irreducible complex plane curve \(C\) of
degree at most \(d\) containing \(\GG\); since \(\GG\subset\RR^2\) is
infinite, the complex conjugate of \(C\) shares infinitely many points with
\(C\) and therefore coincides with \(C\). Use coordinates \((q,r,p)\) on \(C^3\), with the pin last.
Let \(S\subset C^3\) be the
complex Zariski closure of one of the two labeled real sheets from
Lemma~\ref{lem:sheets}. Because a product of analytic functions vanishing
on a connected real-analytic manifold must have a factor vanishing
identically, \(S\) is irreducible. Moreover, both labeled sheets have the
same Zariski closure \(S\): any polynomial vanishing on one sheet vanishes
on an open half of the local analytic graph \(z=k(x,y)\) of
Lemma~\ref{lem:sheets}, hence on the entire local graph by analytic
continuation, and therefore on the other connected sheet as well.

The projection of \(S\) onto the endpoint pair \((q,r)\in C^2\) is
dominant, since distinct pairs on two open real arcs of \(\GG\) are Zariski
dense in \(C^2\). At the same time, \(S\) is contained in the hypersurface
in \(C^3\) cut out by the quadratic polynomial
\(|p-q|^2-|p-r|^2=0\) (extended as a polynomial on \(\CC^6\)), which is a
proper subvariety of \(C^3\) as seen by evaluating at any \(p=q\ne r\) on
\(\GG\). Thus \(S\) is an irreducible component of this intersection of
dimension \(2\), and affine B\'ezout's theorem on the three degree-\(\le d\)
curve equations together with the quadratic equation yields
\(\deg S\le 2d^3\).

Choose a real linear functional \(\ell:\RR^2\to\RR\) that serves as a local
coordinate along \(\GG\) near the point \(w\) of Lemma~\ref{lem:sheets}.
Since \(C\) is not a line on which \(\ell\) is constant, every fiber of
\(\ell\) on \(C\) has cardinality at most \(\deg C\le d\). Consequently,
the coordinatewise linear projection
\(\pi:(q,r,p)\mapsto(\ell(q),\ell(r),\ell(p))\) has finite fibers of size
at most \(d^3\) on \(S\), so the Zariski closure \(Z(F)=\overline{\pi(S)}
\subset\CC^3\) is an irreducible hypersurface of dimension \(2\) and degree
\(\deg F\le\deg S\le 2d^3\) (linear projection of equal dimension does not
increase degree). Because \(\ell\) is real and \(S\) is conjugation-stable,
the irreducible polynomial \(F\) may be chosen in \(\RR[X,Y,Z]\). Near the
projected diagonal point \((\ell(w),\ell(w),\ell(w))\), the projected local
graph \(\mathcal{G}\) parametrized by
\((x,y)\mapsto(\ell(g(x)),\ell(g(y)),\ell(g(k(x,y))))\) depends
nontrivially on both \(x\) and \(y\) (as \(k_x=k_y=1/2\) at the diagonal
and \((\ell\circ g)'(s)\ne0\)), so \(F\) depends on all three variables.
By the identity theorem, every nonempty open piece of \(\mathcal{G}\), and
in particular its open half \(\mathcal{G}_+\) corresponding to \(x<y\) on
one labeled sheet, is Zariski dense in \(Z(F)\).

We now rule out the exceptional (special) case of Solymosi and Zahl's
algebraic Elekes--Szab\'o theorem \cite[Theorem~1.4]{sz} (see also
\cite{rsz}). In that exceptional case, there exists a proper
one-dimensional algebraic subvariety \(E\subsetneq Z(F)\) such that
around every point \((X_0,Y_0,Z_0)\in Z(F)\setminus E\) there are complex
open neighborhoods \(U_1,U_2,U_3\subset\CC\) and biholomorphic maps
\(\psi_1,\psi_2,\psi_3\) with nonvanishing derivatives such that
\(F(X,Y,Z)=0\) is equivalent to \(\psi_1(X)+\psi_2(Y)+\psi_3(Z)=0\) on
\(U_1\times U_2\times U_3\). Because \(\mathcal{G}_+\) is Zariski dense in
\(Z(F)\) while \(E\) is a proper Zariski-closed subset of dimension at
most \(1\), there exists a point \((X_0,Y_0,Z_0)\in\mathcal{G}_+\setminus E\). Solving \(\psi_3(Z)=-\psi_1(X)-\psi_2(Y)\) near \((X_0,Y_0,Z_0)\)
produces a local holomorphic implicit function \(Z=\Phi(X,Y)\) whose
restriction to real \((X,Y)\) near \((X_0,Y_0)\) coincides with the
real-analytic projected sheet \(\tilde{k}(X,Y)\). Differentiating gives
\(\Phi_X/\Phi_Y=\psi_1'(X)/\psi_2'(Y)\), so the holomorphic Blaschke
numerator \(\mathcal{B}(\Phi)\) in \eqref{eq:blaschke} vanishes
identically near \((X_0,Y_0)\). Restricting to real \((X,Y)\) and pulling
back by the real-analytic local diffeomorphism \(\ell\circ g\) shows that
\(\mathcal{B}(P)\) vanishes on a nonempty open patch of the sheet \(P\) in
Lemma~\ref{lem:web}, forcing \(\GG\) to be a circle, a contradiction.

The polynomial \(F\) thus depends on all three variables and admits no such additive representation. Applying Solymosi and Zahl
\cite[Theorem~1.4]{sz} to the real finite grid \(\ell(P)^3\subset\RR^3\)
(of side length \(|\ell(P)|\le n\), with an implicit constant depending
only on \(\deg F\le 2d^3\)) gives \(|Z(F)\cap\ell(P)^3|=O_d(n^{12/7})\).
Since every ordered isosceles triple with pin \(p\) gives a point
\((q,r,p)\) on one of the two sheets contained in \(S\) and each point of \(Z(F)\cap\ell(P)^3\) has
at most \(d^3\) lifts to \(C^3\), we conclude that \(I(P)=O_d(n^{12/7})\).

\subsection*{From isosceles triples to pinned distances}
At any pin \(p\in P\), a positive distance occurring \(j\ge1\) times
accounts for \(j-1\) lost distances and \(j(j-1)\) ordered pairs \((q,r)\)
with \(q\ne r\) and \(|p-q|=|p-r|\). Because \(j-1\le\tfrac12 j(j-1)\) for
all \(j\ge1\), summing over all distances and all pins gives
\[
  \sum_{p\in P}\bigl(n-1-D_P(p)\bigr)\ \le\ \frac{I(P)}{2}.
\]
Averaging over \(p\in P\) completes the proof of Theorem~\ref{thm:main}.
More generally, for each \(t>0\), at most \(I(P)/(2t)\) pins lose \(t\) or more
distances.

\section{Smooth ovals and varying analytic ovals}\label{sec:smooth}
The next result shows that real analyticity in Theorem~\ref{thm:main}
cannot be replaced by \(C^\infty\) smoothness, even when circular arcs are
ruled out completely.

\begin{theorem}\label{thm:smooth}
For every \(\tfrac12<c<1\) there exists a fixed \(C^\infty\) oval of
strictly positive curvature containing no circular arc of positive length,
together with arbitrarily large finite subsets \(P\) of it satisfying
\(D_P(p)\le c|P|\) for every \(p\in P\).
\end{theorem}
\begin{proof}
Choose a compact nowhere dense subset \(K\) of the unit circle of
normalized Lebesgue measure \(\alpha>1/(2c)\) (for instance, remove a
dense sequence of open arcs of total normalized length \(1-\alpha\)). On
each complementary open arc \(J=(a,a+L)\) of \(S^1\setminus K\), place the
strictly positive real-analytic bump
\[
  b_J(\theta)\ =\ e^{-1/L^2}
  \exp\!\left(-\frac{1}{s(1-s)}\right),\qquad
  s\ =\ \frac{\theta-a}{L}.
\]
Extend each \(b_J\) by zero outside \(J\) and set \(b=\sum_J b_J\). For
every integer \(k\ge0\), the \(C^k\) norm of \(b_J\) is bounded by
\(C_k e^{-1/L^2}L^{-k}\), which is \(O_k(L)\) as \(L\to0^+\) and hence
summable over all complementary arcs since
\(\sum_J L=2\pi(1-\alpha)<2\pi\). Thus \(b\in C^\infty(S^1)\) is flat
(all derivatives vanish) at every point of \(K\). For a sufficiently small
fixed \(\epsilon>0\), the radial curve \(r(\theta)=1+\epsilon b(\theta)\)
is \(C^2\)-close to the unit circle and therefore defines a \(C^\infty\)
oval of strictly positive curvature.

Suppose for contradiction that this oval contained a circular arc of
positive length. Because \(K\) is nowhere dense, that circular arc would
intersect the interior of some complementary interval \(J\) in a nonempty
open subarc. Since \(b_J\) is real-analytic on \(J\), the circle equation
would hold throughout \(J\) by analytic continuation. At either endpoint of
\(J\) (which lies in \(K\)), flatness of \(b\) implies that the oval shares
its entire \(2\)-jet, and hence its unique osculating circle, with the unit
circle. The circular arc would therefore have to lie on the unit circle,
contradicting the strict positivity of \(b_J\) on \(J\).

Finally, rotate a regular \(N\)-gon uniformly at random on the unit circle.
The expected number of vertices whose angles fall in \(K\) is \(\alpha N\),
so some rotation places a subset \(P\) of at least \(\alpha N\) vertices
inside \(K\). Because \(b\equiv0\) on \(K\), all points of \(P\) lie on
the oval. Every distance among points of \(P\) is a chord length of the
regular \(N\)-gon, so for every \(p\in P\),
\[
  D_P(p)\ \le\ \lfloor N/2\rfloor\ \le\ \frac{|P|}{2\alpha}\ <\ c|P|.
\]
Letting \(N\to\infty\) yields arbitrarily large samples \(P\).
\end{proof}

There is also a quantitative obstruction to removing the degree dependence
from the algebraic part of Theorem~\ref{thm:main}. For each \(d\ge3\),
consider the real algebraic curve
\[
  x^2+y^2-1+\epsilon\,\operatorname{Im}\!\big((x+iy)^d\big)\ =\ 0.
\]
In polar coordinates this reads \(r^2-1+\epsilon r^d\sin(d\theta)=0\),
whose radial derivative at \(\epsilon=0,\,r=1\) equals \(2\) uniformly in
\(\theta\). Hence, for any sufficiently small nonzero \(\epsilon\), its
component near the unit circle is a compact real-analytic oval of strictly
positive curvature. It meets the unit circle at the \(2d\) vertices of the
regular \(2d\)-gon \(\sin(d\theta)=0\) (attaining B\'ezout's bound for
intersection with a circle), yet it is noncircular because the unit circle
does not satisfy the equation identically. Every vertex of this regular
\(2d\)-gon sees exactly \(d\) positive distances, so any constant \(K_d\)
supporting a bound \(\max_{p\in P}D_P(p)\ge n-1-K_d n^{5/7}\) for all
\(n\) must satisfy
\[
  K_d\ \ge\ (d-1)(2d)^{-5/7}.
\]
Moreover, \(\epsilon\) may be chosen arbitrarily small for each \(d\),
producing noncircular algebraic ovals converging to the unit circle in any
fixed \(C^k\) norm while attaining the \(\lfloor n/2\rfloor\) bound on
samples of size \(2d\).

Finally, if the degree is allowed to depend on the point set, an algebraic
oval imposes no geometric restriction on finite convex configurations at
all.

\begin{lemma}\label{lem:interpolate}
For any \(n\ge3\) points \(p_1,\ldots,p_n\in\RR^2\) in strictly convex
position, there exists a real polynomial \(F\) with uniformly positive
definite Hessian on \(\RR^2\) such that the compact level curve \(F=1\) is
a regular positively curved oval passing through all \(p_i\).
\end{lemma}
\begin{proof}
Since each \(p_j\) is an exposed point of \(\operatorname{conv}\{p_1,
\ldots,p_n\}\), choose unit outward support vectors \(u_j\) such that
\(u_j\cdot(p_i-p_j)<0\) for all \(i\ne j\). Fix \(B\) strictly larger than
the diameter of \(\{p_1,\ldots,p_n\}\) and set
\(a_j(x)=1+u_j\cdot(x-p_j)/B\); then \(a_j(p_j)=1\) while
\(0<a_j(p_i)<1\) for all \(i\ne j\). Choose \(\delta>0\) small enough that
\(b_i:=1-\delta|p_i|^2>3/4\) for every \(i\). As \(k\to\infty\), the matrix
\(A_k=\bigl(a_j(p_i)^{2k}\bigr)_{1\le i,j\le n}\) converges to the identity
matrix, so for all sufficiently large \(k\) the vector \(w=A_k^{-1}b\)
exists and is entrywise strictly positive. Define
\[
  F(x)\ =\ \delta|x|^2+\sum_{j=1}^n w_j\,a_j(x)^{2k}.
\]
Then \(F(p_i)=1\) for every \(i\). Because \(2k-2\) is even and \(w_j>0\),
each summand \(w_j a_j(x)^{2k}\) has positive semidefinite Hessian
everywhere on \(\RR^2\), so \(\nabla^2 F\succeq 2\delta I_2\) uniformly.
Thus \(F\) is strictly convex and coercive, its sublevel set \(\{F\le1\}\)
is compact with nonempty interior (the midpoint of \(p_1\) and \(p_2\)
satisfies \(F<1\) by strict convexity), and its unique critical point is
its global minimum in \(\{F<1\}\). Consequently \(\{F=1\}\) is a regular
analytic boundary of strictly positive curvature containing every \(p_i\).
\end{proof}

It follows that proving the \(\lfloor n/2\rfloor\) bound for \emph{every}
finite sample on \emph{every} algebraic oval, without a degree-dependent
lower threshold on sample size, is equivalent to Erd\H{o}s's unrestricted
convex-polygon conjecture. The interpolation degree in
Lemma~\ref{lem:interpolate} and the degree-dependent cutoff in
Theorem~\ref{thm:main} therefore cannot be exchanged without a genuinely
new mechanism.

\section*{Supporting formal verification}
The analytic continuation and the characterization of the circle are proved
in Section~2. Section~\ref{sec:grids} applies the incidence theorems
of~\cite{cps,sz}. The accompanying Lean~4.33.1 project, archived with the
first version (\href{https://doi.org/10.5281/zenodo.24747778}{doi:10.5281/zenodo.24747778})
independently verifies six supporting lemmas under the standard axioms
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}: the
finite jet identities and constant-speed derivatives used in
Lemma~\ref{lem:web} (\texttt{ChordJets.lean}) and the distance-shell
counting and averaging estimates yielding the final pinned-distance bound
(\texttt{ShellCounts.lean}).

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng selected Erd\H{o}s's pinned-distance problem for
investigation and directed the mathematical analysis and revisions.
Codex assisted with the literature search, the bisector and
curvature arguments, the Lean formalization of the six supporting lemmas,
and the drafting and revision of the manuscript. The incidence bounds
invoked in Section~\ref{sec:grids} are the published theorems cited below.

\end{document}